\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Ramsey Cayley graphs and the structure of small subgroups},
  pdfauthor={Bangzhu Li},pdfsubject={Combinatorics and finite groups}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}
\newtheorem{cor}{Corollary}
\newcommand{\D}{\Delta}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\lo}{\mathcal L}
\newcommand{\calD}{\mathcal D}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\title{Ramsey Cayley graphs and\\the structure of small subgroups}
\author{Bangzhu Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A random Cayley graph uses the same random bit for all edges with a
given difference, up to inversion. We show how the number of small
subgroups controls the largest clique and the largest independent set.
Write $L=\log_2|G|$ and let $s_{p,L}$ count the $p$-subgroups of $G$
of order at most $L$. By imposing opposite colours on certain pairs
of inverse orbits, we obtain a Cayley graph in which both sizes are
$O(L+\log_2(s_{2,L}s_{3,L}))$. With independent fair bits, a polynomial
bound in $|G|$ on the number of \emph{all} subgroups of order at most
$L$ suffices for an $O(L)$ bound with high probability. We give exact
criteria for this probabilistic conclusion along two families of growing
order. For abelian groups the criterion is generator rank $O(L/\log L)$.
The sufficient direction also follows from work of Qilong Li. For general
and special linear groups and their projective quotients in dimension
at least two, the criterion is $p\ge L^\delta$ eventually for some
fixed $\delta>0$, where $p$ is the characteristic. A Lean~4 formalisation proves
the four theorems, the corollary and the simultaneous recolouring result.
\end{abstract}

\section{Introduction}
Let $G$ be a finite group of order $N\ge2$, and put $L=\log N$.
All logarithms are to base two unless a base is indicated.
Alon's conjecture asks whether every such $G$ admits a Cayley graph
in which every clique and every independent set has size at most $CL$,
for a single absolute constant $C$.

To describe the constraint imposed by the group, give each nonidentity
element a colour $c(g)\in\{0,1\}$, with $c(g)=c(g^{-1})$.
Join distinct $x,y\in G$ precisely when $c(x^{-1}y)=1$.
The symmetry of $c$ makes the graph undirected, and left multiplication
preserves every edge because $(zx)^{-1}(zy)=x^{-1}y$. For sets
$A,B\subseteq G$ we write
\[
 A^{-1}B=\{a^{-1}b:a\in A,\ b\in B\},\qquad \D(A)=A^{-1}A.
\]
Thus a set $A$ of at least two vertices is a clique if all elements of
$\D(A)\setminus\{1\}$ have colour one, and an independent set if all
have colour zero. We call $A$ \emph{bad} if these differences use at
most one colour. This convention includes singletons. The quantity
we seek to minimise is
\[
 M(G,c)=\max\{|A|:A\subseteq G\text{ is bad}\}.
\]

\subsection{How many random choices does a set test?}
In the independent model we toss one fair coin for each inverse orbit
$[g]=\{g,g^{-1}\}$ with $g\ne1$. An involution gives a one-element
orbit. Write $q(A)$ for the number of these orbits met by
$\D(A)\setminus\{1\}$. For any fixed $A$ with $|A|\ge2$,
\[
 \Prb(A\text{ is bad})=2^{1-q(A)}.
\]
Indeed there are $2^{q(A)}$ equally likely assignments and exactly two
that make all the required colours agree.

Consider first an $m$-set whose unordered pairs all give different
orbits. It tests $\binom m2$ bits. There are at most $N^m=2^{mL}$
possible $m$-sets, so the union bound over sets of this kind is at
most $2^{mL+1-\binom m2}$. This tends to zero as soon as
$m\ge(2+\varepsilon)L$ for fixed $\varepsilon>0$.
Now take $A=zH$ for a subgroup $H$ of order $m$. Then
\[
                    \D(zH)=H,\qquad q(zH)\le m-1.
\]
The same number of pairs now tests only linearly many bits.
In fact every left coset of $H$ tests \emph{exactly the same} bits.
Counting all $m$-sets at the rate $N^m$ loses the very information
that makes these events likely. We need a count adapted to the size
of the difference set, including for sets that are only partly
contained in a coset.

Conlon, Fox, Pham and Yepremyan \cite[Theorem~1.1]{cfpy} prove
$M(G,c)=O(L\log L)$ with high probability for arbitrary groups in
the independent model. For elementary abelian $2$-groups the extra
factor occurs in this model \cite{green,mra}. For the existence
problem one can choose the distribution of the colouring.
Schildkraut \cite[Theorem~1.6]{schild} obtains a logarithmic bound
under an arithmetic restriction on the part of $N$ supported on
$2$ and $3$. The symmetric groups were treated in \cite{sn}.

\subsection{Two bounds in terms of small subgroups}
For real $t\ge1$ let $s_t(G)$ count the subgroups of order at most $t$,
and let $s_{p,t}(G)$ count those of $p$-power order. We include the
trivial subgroup and count distinct conjugates separately. Put
\[
 \sigma_t=s_{2,t}(G)s_{3,t}(G),\qquad \lo=L+\log\sigma_L.
\]
For instance, to specify a pair of subgroups of the two indicated
kinds, one needs at most $\ceil{\log\sigma_L}$ bits once a public
ordering of the pairs is fixed. This is how the logarithm enters
the first theorem.

\begin{theorem}[Two primes]\label{power}
Every finite group of order $N\ge2$ has an inverse-invariant colouring
with $M(G,c)=O(\lo)$, with an absolute implied constant.
\end{theorem}

If $\sigma_L\le N^b$, then $\lo\le(1+b)L$. One useful way to check
this hypothesis is to take a Sylow $p$-subgroup $P_p$ for each of
$p=2,3$. Every $p$-subgroup lies in one of at most $N$ conjugates
of $P_p$. Each time we adjoin an element outside the subgroup generated
so far, its order grows by a factor of at least $p$. Hence a subgroup
of order at most $L$ can be generated by $\floor{\log_p L}$ elements
or fewer. Padding with identities gives
\[
                 s_{p,L}(G)\le N|P_p|^{\floor{\log_p L}}.
\]
In particular $\log(|P_2||P_3|)=O(L/\log(2L))$ suffices.
The theorem itself asks only for the counts, and involves no prime
other than two and three.

Our second bound keeps all the inverse-orbit bits independent.
There is then no mechanism for excluding particular differences in
advance. We pay for the entire subgroup that arises in the proof.

\begin{theorem}[Independent bits]\label{th}
Fix $b\ge0$. Suppose
\[
                              s_L(G)\le N^b. \tag{I}
\]
Let $\ell=\floor L$. There is a constant $C_0(b)$ such that for every
fixed integer $C\ge C_0(b)$ and all sufficiently large $N$ in terms
of $b,C$, the independent model with $m=C\ell$ satisfies
\[
              \Pr(M(G,c)\ge m)\le 4(m+3)2^{-\floor{m/8}}.
\]
\end{theorem}

For fixed $b$ and sufficiently large fixed $C$, the exponential decay
in $m$ dominates the factor $4(m+3)$. Thus (I) gives an $O_b(L)$ bound
with probability tending to one. The subgroup counts in the two
theorems can differ considerably. For $G=\F_5^r$, for example,
$\sigma_L=1$, while every vector subspace of dimension at most
$\floor{\log_5 L}$ contributes to $s_L(G)$.

\subsection{When independent bits suffice}
In the next two theorems $N$ tends to infinity along a sequence.
An $O(L)$ bound with high probability means that some fixed $C$
satisfies $\Prb(M(G,c)\le CL)\to1$ along that sequence.
The constant may depend on the sequence.

\begin{theorem}[Abelian groups]\label{abel}
On a sequence of finite abelian groups the independent model satisfies
$M(G,c)=O(L)$ with high probability if and only if the minimum number
of generators satisfies $r(G)=O(L/\log L)$.
\end{theorem}

For a cyclic group the rank is one. For $G=\F_p^r$ it is $r$,
whereas $L=r\log p$. At a fixed prime the rank condition fails as
$r\to\infty$. On $\F_5^r$, for example, Theorem~\ref{power} gives
a colouring with $M=O(r)$, while Lemma~\ref{uniform} gives a clique
of size at least $r\log r/80$ with high probability in the independent
model. We prove Theorem~\ref{abel} in Section~\ref{sec:abelian}.

\begin{cor}[Schildkraut's Question 12.6]\label{q}
Let $D_n=\operatorname{lcm}(1,\ldots,2^{2^n})$ and
$G_n=(\Z/D_n\Z)^n$. There is an absolute $C$ such that for every
$n\ge1$ some Cayley graph on $G_n$ has clique and independence numbers
at most $C\log |G_n|$.
\end{cor}

\paragraph{Related work on abelian groups.}
Qilong Li \cite[Corollary~1.4]{qli} obtains the sufficient direction
of Theorem~\ref{abel} from an edge discrepancy estimate.
For $r=o(L/\log L)$, his Theorem~1.2 gives the sharper leading
constant $2$ for both parameters. In Corollary~\ref{q} we have
$r=n$ and $L\ge n2^n$, so this family lies in that smaller range.
The examples in \cite[\S9]{qli} establish sharpness in the worst case.
The necessity direction of Theorem~\ref{abel} concerns each sequence
of groups. Whenever the rank condition fails, we find a subsequence
on which $M/L$ tends to infinity in probability.

For the next family the obstruction comes from an additive subgroup
inside the matrices. A large rectangular block above the diagonal
can vary freely, and multiplication of the resulting unipotent
matrices adds their blocks. This gives an elementary abelian subgroup
whose rank depends on the characteristic.

\begin{theorem}[Linear groups]\label{linear}
Let $G$ range along a sequence of groups
$\GL_d(q),\SL_d(q),\PSL_d(q)$ or $\PGL_d(q)$, where $d\ge2$ and
$q=p^f$ with $p$ prime. In the independent model $M(G,c)=O(L)$
with high probability if and only if
\[
                         \liminf \frac{\log p}{\log L}>0.
\]
\end{theorem}

Equivalently, $p\ge L^\delta$ eventually for some fixed $\delta>0$.
For example, letting $d$ grow at fixed $q$ violates the condition,
whereas keeping $d$ fixed and taking prime fields of growing order
satisfies it. Section~\ref{sec:linear} proves both directions of
Theorem~\ref{linear}, beginning on page~\pageref{sec:linear}.

\subsection{Overview of the proofs}
The two upper bounds have the same counting problem at their core.
A large difference set makes monochromaticity unlikely. A small
difference set makes the target easier to describe. We group targets
by the number of differences and show in each range that the second
effect compensates for the loss in the first.

\head{Pairing colours (Theorem~\ref{power})}
Section~\ref{sec:power} pairs certain inverse orbits and gives them
opposite colours. This forbids a short sequence of powers in the
differences of any bad set. Gupta's structure theorem \cite{gupta}
supplies a subgroup and a set of words whose translates cover the
target. Section~\ref{sec:encode} turns the forbidden powers into a
bound on the number of choices for the subgroup. Sections~\ref{sec:bip}
and~\ref{sec:decode} then recover many translates from a few differences.
Proposition~\ref{sim} also controls the effect of recolouring a
subgroup of order $2^a3^b$.

\head{Counting witnesses (Theorem~\ref{th})}
Section~\ref{sec:iid} works with one set in place of a pair of sets.
Hypothesis~(I) takes over the role of the forbidden powers. The
argument also shows why, for the smallest difference sets, it suffices
to describe a small subset witnessing many differences.

\head{The two thresholds (Theorems~\ref{abel} and~\ref{linear})}
Section~\ref{sec:families} counts small subgroups to apply
Theorem~\ref{th}. In the opposite direction, Lemma~\ref{uniform}
finds large cliques and independent sets inside elementary abelian
subgroups. The estimate is uniform in the prime, which allows the
field to vary with the group. Corollary~\ref{q} follows from the
abelian case.

\section{A colouring built from powers}\label{sec:power}

We begin with a way of correlating the colours that rules out
certain bad sets before any probability estimate is made. We use a
variant of \cite[Construction~10.3 and Lemmas~10.4--10.5]{schild}.
Call $g$ \emph{active} if $g\ne1$ and $\gcd(\ord(g),6)=1$. On the
active inverse orbits draw an undirected edge from $[g]$ to $[g^2]$.
Fix a maximal matching in this graph. For each matched pair toss one
fair coin to decide which end gets colour one, and give the other
end colour zero. Give every remaining orbit, including each inactive
orbit, its own fair coin. Use independent coins for these choices.

For example, write $\Z/7\Z$ additively. Its three nonzero orbits
$[1],[2],[3]$ form a cycle under doubling, since $4=-3$ and $6=-1$.
If $[1]$ and $[2]$ are matched, then $\{0,1,2\}$ cannot be bad.
The two differences $1$ and $2$ already have opposite colours.
For longer cycles we will use a consequence that holds for every
maximal matching.

The construction also permits a change of colours after the coins
have been tossed. For a subgroup $H$, a symmetric prescription is
a colouring $c$ of $H\setminus\{1\}$ with $c(h)=c(h^{-1})$.
A replacement uses $c$ there and keeps the original colours outside
$H$. Write $M_{\rm new}$ for the largest bad set in the resulting graph.

\begin{prop}\label{sim}
There are an absolute constant $C_0$ and a positive integer $u$. Fix $C\ge C_0$ and put
$n=\ceil{C\lo}$. For all sufficiently large $N$ in terms of $C$, except on
an event of probability at most
\[
              u\,2^{1-n/8}+\sum_{j=u}^n 2^{1-jn/8},                \tag{1}
\]
the original colouring has $M<2n$. On the \emph{same} outcome, for every
$H\le G$ of order $2^a3^b$ and every symmetric prescription $c$ on $H\setminus\{1\}$,
replacing the colours on $H$ by $c$ gives
\[
                 M_{\rm new}<\max\{3n,M(H,c)+n\}.                  \tag{2}
\]
\end{prop}

The order of the choices matters. We fix the matching, sample the
colouring, and may then choose both $H$ and $c$ after inspecting the
sample. Each replacement starts from that same original colouring.
The assertion concerns one replacement at a time.

\begin{proof}[Proof of Theorem~\ref{power} from Proposition~\ref{sim}]
Fix one sufficiently large absolute $C$. Since $n\ge CL$, the first
term of (1) tends to zero, and the sum is at most
$2^{1-un/8}/(1-2^{-n/8})$. Thus for all sufficiently large $N$ there
is an outcome with $M<2n\le 2C\lo+2$. For the finitely many remaining
orders use $M\le N$ and increase the absolute constant.
\end{proof}

\subsection{One event for all recolourings}\label{sec:event}
We reduce Proposition~\ref{sim} to an estimate about disjoint sets
$X$ and $Y$. The point of using two sets is that we can place them in
different cosets of $H$. Their cross differences then keep their
original colours, even when the internal colours are chosen adversarially.

\head{A restriction on four powers}
The map $[g]\mapsto[g^2]$ is well defined because squaring respects
inversion. It permutes the active orbits. Indeed $g^2$ generates the
same cyclic group as $g$, and squaring is a bijection on this group
of odd order. There is no loop, since $g^2=g$ or $g^2=g^{-1}$ would
give order one or three. A cycle of length two contributes just one
undirected edge.

Consider four consecutive vertices
\[
                     [g],\quad [g^2],\quad [g^4],\quad [g^8].
\]
At least one of the three successive edges belongs to the matching.
Otherwise both endpoints of the middle edge would be unmatched,
since all edges incident to either of them appear in this list.
We could then add the middle edge. This also covers the short cycles
where some vertices repeat.

Call $X$ \emph{admissible} if there is no active $g$ with
$\{g,g^2,g^4,g^8\}\subseteq\D(X)$. The definition depends only on
$X$. Every bad set is admissible, since the displayed orbits include
a matched pair. For a subgroup $H$ of order $2^a3^b$, Lagrange's
theorem excludes all active elements from $H$. Thus the same argument
applies to every bad set after a replacement on $H$.

\head{Probability for a fixed set of differences}
Let $D\subseteq G\setminus\{1\}$ be nonempty and fixed before the
colours are sampled. Suppose $D$ meets $q$ inverse orbits. If it meets
both ends of a matched edge, it cannot be monochromatic. Otherwise
its $q$ orbit colours are read from $q$ distinct independent coins,
some with their values reversed. In this case the probability is
$2^{1-q}$. As $q\ge |D|/2$, in both cases
\[
            \Prb(D\text{ monochromatic})\le 2^{1-|D|/2}.           \tag{3}
\]
This estimate is for the original sample. Two different sets $D$
may depend on many of the same coins. We will use only a union bound
over fixed sets of differences.

\head{Separating the cosets}
Let $\mathcal E$ be the event that there exist disjoint $n$-sets $X,Y$
with $X$ admissible and $X^{-1}Y$ monochromatic in the original sample.
There is no admissibility requirement on $Y$. We show that outside
$\mathcal E$ both conclusions of the proposition hold.

First, any original bad set of size at least $2n$ would give such
$X,Y$ by taking two disjoint $n$-subsets. Next fix a replacement on
$H$, and partition a new bad set $A$ by the left cosets of $H$.
Every part has size at most $M(H,c)$, since
$(zh)^{-1}(zh')=h^{-1}h'$ for $h,h'\in H$.

Suppose $|A|\ge3n$ and at least $n$ points lie outside a largest
part. We can divide the parts into two collections, each containing
at least $n$ points in total. If a largest part has size at least $n$,
take it alone on one side. Otherwise add whole parts until their total
first reaches $n$. The total is then less than $2n$, leaving more
than $n$ points on the other side. Choose $n$ points from each
collection for $X$ and $Y$. For every $x\in X$, $y\in Y$ we have
\[
            xH\ne yH\quad\Longrightarrow\quad x^{-1}y\notin H.
\]
Every cross colour is unchanged, and $X$ is admissible by the
four-power restriction. This gives $\mathcal E$, a contradiction.
Consequently $|A|<3n$ or $|A|<M(H,c)+n$, proving (2). This reduction
removes $H$ and $c$ entirely from the probability estimate.

\head{Grouping the pairs by the number of differences}
For a candidate pair put
\[
       D_{XY}=X^{-1}Y,\qquad j=\ceil{|D_{XY}|/n},\qquad k=j^2.
\]
We call all pairs with the same $j$ a layer. Fixing $x$ gives $n$
distinct differences, and there are only $n^2$ pairs of points.
Hence $1\le j\le n$. For $j\ge2$ we have
$|D_{XY}|>(j-1)n\ge jn/2$, and the same lower bound holds for $j=1$.
By (3) the probability for a fixed pair of sets is at most $2^{1-jn/4}$.
Thus a count of $2^{jn/8}$ pairs in this layer would give the desired
contribution $2^{1-jn/8}$ to (1).

\head{What must be counted}
We count by writing down descriptions. A description is a binary
string from which a fixed rule recovers one object. If every object
has a description of length $b$, there are at most $2^b$ objects.
It does no harm if several strings
recover the same object. For instance, once $g$ is given, the list
$x,xg,\ldots,xg^{a-1}$ is determined by its first point and its
length. A single difference can similarly determine many steps of
a tree. The cost of a new point then depends on the number of
available differences.

The object we describe changes with $j$. The constants $K$ and $u$
will be fixed in Sections~\ref{sec:decode} and~\ref{sec:probability}.
The table summarises the reason for each choice.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Range & Main observation & Object counted \\
\midrule
$j>K\log n$ & $n\log n$ fits the bound & The pair $X,Y$ via a tree \\
$u\le j\le K\log n$ & Few translates cover the sets & The pair inside two covers \\
$1\le j<u$ & A few points test many differences & Two small subsets \\
\bottomrule
\end{tabular}
\end{center}
In the last row it suffices that every bad pair yields at least one
such witness. We can then sum probabilities over witnesses, however
many pairs give the same witness.

\head{From cross differences to internal differences}
We know $|X^{-1}Y|\le jn$ and need a bound for $|X^{-1}X|$.
For every $d\in\D(X)$ choose one pair $(x_d,x'_d)$ representing it.
There is an injection
\[
 \D(X)\times Y\longrightarrow D_{XY}\times D_{XY}^{-1},\qquad
 (d,y)\longmapsto(x_d^{-1}y,\,y^{-1}x'_d).
\]
Multiplying the two outputs gives $d$, so we know the chosen pair
and can recover $y$ from the first output. Interchanging the two
sides gives the other inequality in
\[
      |\D(X)|,\ |\D(Y)|\le |D_{XY}|^2/n\le kn .
\]
We first exploit this estimate for $X$, the side on which we know
the four-power restriction. We will recover a cover of $Y$ from the
same information.

\subsection{From few differences to a structural cover}\label{sec:struct}
Our goal here is to cover $X$ by a bounded number of right translates
of a single set $P$. The set $P$ will have two parts, words in a short
list of generators and a subgroup $I$. We will need both an upper
bound on $|P|$ and a way to transfer the restriction on $\D(X)$ to
subgroups of $I$. Throughout this subsection $|\D(X)|\le kn$ is the
only assumption on the differences.

\head{Products with many representations}
For $g\in G$ define
\[
 r(g)=|\{(x,y)\in X^2:xy^{-1}=g\}|,\qquad
 S=\{g:r(g)\ge n/(2k)\},\qquad R=S^2.
\]
The order of the factors is important. Our hypothesis concerns
$X^{-1}X$, whereas $r$ counts representations in $XX^{-1}$.
To pass between them, note that
\[
                xy^{-1}=zw^{-1}\quad\Longleftrightarrow\quad
                z^{-1}x=w^{-1}y.
\]
Hence $\sum_g r(g)^2$ counts the same quadruples as the sum of
squares of the multiplicities of differences in $\D(X)$. These
multiplicities sum to $n^2$. Cauchy--Schwarz gives
\[
          \sum_g r(g)^2\ge \frac{n^4}{|\D(X)|}\ge\frac{n^3}{k}.
\]
On the other hand $\sum_{g\notin S}r(g)^2\le (n/(2k))\sum_g r(g)
=n^3/(2k)$. Since each $r(g)\le n$, the contribution from $S$
requires $|S|\ge n/(2k)$. Also $1\in S=S^{-1}$.

\head{Bounding products of popular elements}
For each element of $S^t$, $t\ge1$, fix one factorisation
$g_1\cdots g_t$ with $g_i\in S$. For this factorisation there are at
least $(n/(2k))^t$ choices of pairs $g_i=x_i y_i^{-1}$ with
$x_i,y_i\in X$. Record only
\[
       \big(x_1,\ y_1^{-1}x_2,\ \ldots,\ y_{t-1}^{-1}x_t,\ y_t\big)
                  \in X\times\D(X)^{t-1}\times X.
\]
Multiplying the entries, with the last one inverted, recovers the
product. The fixed factorisation is now known. Since
$y_1=g_1^{-1}x_1$, the first intervening difference recovers $x_2$.
Continuing in this order recovers every pair. Consequently
\[
          |S^t|\left(\frac{n}{2k}\right)^t
                   \le n^2|\D(X)|^{t-1}\le n^2(kn)^{t-1}.
\]
For an element of $SX$ fix a factorisation $gx$, represent
$g=x_1y_1^{-1}$ and record $(x_1,y_1^{-1}x)$. This gives
$|SX|n/(2k)\le n|\D(X)|$. In particular, using $R^4=S^8$ and
$k=j^2$, we obtain
\[
 |S^t|\le 2^t n k^{2t-1},\qquad |SX|\le 2nk^2,\qquad
 |R^4|\le256 n j^{30}.                                               \tag{4}
\]

\head{Two covering arguments}
Choose a maximal family of disjoint translates $Se$, $e\in E\subseteq X$.
They all lie in $SX$, so $|E|\le |SX|/|S|\le4k^3$. By maximality
each $Sx$, $x\in X$, meets some $Se$. Solving $sx=s'e$ gives
$x=s^{-1}s'e\in Re$, whence $X\subseteq RE$.

Apply the same argument on the other side to a maximal disjoint
family $zS$ with $z\in S^4$. The number of centres is at most
$|S^5|/|S|\le64k^{10}$. If $wS$ meets $zS$, then $w\in zR$.
Adding the identity and the inverses of the centres therefore gives
\[
       1\in Z=Z^{-1}\subseteq R^3,\qquad |Z|\le129k^{10},
       \qquad R^2\subseteq ZR.
\]
This is the approximate group property we need. The symmetric set
$R$ contains the identity and its square is covered by a controlled
number of left translates of $R$.

\head{The structural input}
We write $F(j)=2^{A(\log(2j))^B}$ for an upper bound whose absolute
constants may be enlarged a finite number of times. Two consequences
will be used later. First $\log F(j)=O(j)$, since any fixed power of
$\log(2j)$ is $O(j)$. Second, uniformly for $j\le K\log n$ at fixed
$K$, we have $\log F(j)=O_K((\log\log n)^B)=o(\log n)$, so
$F(j)=n^{o(1)}$.

Apply \cite[Theorem~1.1(1)]{gupta} to $R$ in the ambient group $G$,
with parameter $129k^{10}$. We obtain a symmetric coset nilprogression
$P\subseteq R^4$ and a set $W$ such that
\[
                  R\subseteq WP,\qquad |W|\le F(j).
\]
We spell out the part of this description used in the counting
argument. By \cite[\S2.2]{gupta} there are groups
$I\trianglelefteq G_0\le G$, elements $v_1,\ldots,v_r\in G_0$
and positive real numbers $N_1,\ldots,N_r$ such that
\[
 P=\{w(v_1,\ldots,v_r)h:\ h\in I,\ \#_i(w)\le N_i
                          \text{ for every }i\}.
\]
Here $r$ is bounded by a fixed power of $\log(2j)$ up to an absolute
factor. A word is an ordered product of letters $v_i^{\pm1}$.
The number $\#_i(w)$ counts both signs of the index $i$, even when
two indices give the same group element. The empty word gives
$I\subseteq P$. Inverting a word preserves these bounds. In particular,
inverting the cover $R\subseteq WP$ gives $R\subseteq PW^{-1}$,
so
\[
                    X\subseteq PW^{-1}E.
\]
There are at most $4k^3F(j)$ right translates in this cover. We will
use the existence of one translate containing many points, without
having to list all the elements of $W^{-1}E$.

\head{Transferring density to a subset of $R^4$}
For any nonempty $T\subseteq R^4$, we have
\[
 |T^{-1}X|\le |R^5 E|\le |S^{10}|\,|E|
         \le 2^{10}nk^{19}\cdot4k^3=Dn,\qquad D=2^{12}k^{22}.
\]
There are $|T|n$ pairs $(t,x)$ and at most $Dn$ values of $t^{-1}x$.
For some value $z$ at least $|T|/D$ pairs give this value. For fixed
$z$ each $t$ determines $x=tz$, so the set
\[
       B=\{t\in T:tz\in X\}
       \quad\text{satisfies}\quad
       |B|\ge |T|/D,\qquad z^{-1}B^{-1}Bz\subseteq\D(X).
\]
We may choose a different $z$ for each $T$. Conjugation preserves
orders and commutes with taking powers. Hence any forbidden sequence
of powers in $B^{-1}B$ would also occur in $\D(X)$, regardless of
the choice of $z$.

\subsection{Why only two primes enter the count}\label{sec:encode}
The subgroup $I$ is contained in $P\subseteq R^4$, so (4) bounds
its order by $256nj^{30}$. Counting arbitrary subgroups of this
order could be expensive. We first bound every abelian subgroup of
$I$ of order coprime to six. We then use two generation results to
separate the parts of $I$ that cost more to specify.

\head{An injection forced by the missing powers}
Let $T\le I$ be abelian of order coprime to six. Use the last part
of Section~\ref{sec:struct} to choose $B\subseteq T$ of size at least
$|T|/D$ with $Bz\subseteq X$. Write the group operation of $T$
additively. The four prohibited powers become multiples by $1,2,4,8$.
We use the first difference as a variable and test the other three
at once by the map
\[
 B^4\longrightarrow T^3,\qquad
 (x,b,c,d)\longmapsto(b+2x,c+4x,d+8x).                                \tag{5}
\]
Suppose the outputs agree for two tuples, and put $a=x-x'$.
Then
\[
 a\in B-B,\qquad 2a=b'-b,\qquad 4a=c'-c,\qquad 8a=d'-d.
\]
If $a\ne0$, write $t$ for the corresponding element of $T$ in
multiplicative notation. The element $g=z^{-1}tz$ is active, and
$z^{-1}t^iz=g^i$ belongs to $\D(X)$ for $i=1,2,4,8$.
Admissibility rules this out. Thus $x=x'$ and the remaining three
coordinates also agree. Injectivity gives
\[
           |T|^4/D^4\le |B|^4\le |T|^3,\qquad |T|\le D^4.
\]
The gain comes from fitting four independent choices from $B$ into
three coordinates of $T$.

\head{Generating the subgroup}
The theorem of Breuer and Guralnick \cite[Theorem~1.1]{bg} says that
for a set of primes $\pi$ a finite group is generated by a
$\pi$-subgroup and a $\pi'$-subgroup. The orders of these two groups
have prime factors inside and outside $\pi$, respectively. First take
$\pi=\{2\}$ in $I$. Then take $\pi=\{3\}$ in the resulting odd-order
subgroup $R_0$. This gives
\[
 I=\langle P_2,R_0\rangle,\qquad R_0=\langle P_3,J\rangle,\qquad
 I=\langle P_2,P_3,J\rangle ,
\]
where $P_2,P_3$ are subgroups of $2$-power and $3$-power order and
$\gcd(|J|,6)=1$. These are statements about generation. We recover
$I$ by taking the subgroup generated by the three lists of elements,
so there is no need for a product formula for their orders.

The bound from (5) applies directly to abelian subgroups of $J$.
To deduce a bound on $J$ itself, apply \cite[Theorem~1.3]{schild}
to $J$ as both set and ambient group. We may take $K=1$, since $J^2=J$,
and $d=5$, since every subquotient has odd order. For $|J|>1$ this
gives a commuting set of size at least
$\exp(c(\log |J|)^{1/8})$ for an absolute $c>0$. The subgroup it
generates is abelian and has order coprime to six. Hence
\[
 \exp(c(\log |J|)^{1/8})\le D^4,\qquad
 \log |J|\ll (1+\log D)^8\ll (\log(2j))^8\ll j .
\]
The bound on $\log |J|$ holds also for the trivial group. Each time
we adjoin an element outside the subgroup generated so far, the order
at least doubles. Thus we can specify $J$ by $O(j)$ elements of $G$,
at a cost of $O(jL)$ bits.

\head{Stopping a generating chain at the cutoff $L$}
Put $U=256nj^{30}$. We have $L\le U$ and $|P_p|\le U$ for $p=2,3$.
Fix a chain from the trivial group to $P_p$ obtained by adjoining
one new generator at each strict step. Let $Q_p$ be the last member
of order at most $L$. If $P_p=Q_p$ there is nothing more to send.
Otherwise the first further step crosses $L$, and each later step
at least doubles the order. If there are $a$ further steps, then
$2^{a-1}L<|P_p|\le U$. In either case
\[
                      a\le 1+\floor{\log(U/L)}.
\]

Choose a public ordering of the possible pairs $(Q_2,Q_3)$ and
send the index of the pair followed by the two lists of remaining
generators, padding them with identities to the prescribed length.
For a list of length $b$ there are $N^b$ choices. Taking one index
for each list avoids a separate rounding cost per entry. The two
prime-power subgroups together therefore cost at most
\[
 \log\sigma_L+2L(1+\log(U/L))+O(1)
       \ll (\log(2C)+j)\lo .                                         \tag{6}
\]
To see the last estimate, use $n\le2C\lo$ to obtain
\[
 \log(U/L)\le 9+\log C+\log(\lo/L)+30\log j .
\]
Now $L\le\lo$, $\log\sigma_L\le\lo$ and $L\log(\lo/L)=O(\lo)$,
the last by $\log t=O(t)$ for $t\ge1$. Adding the list for $J$
preserves the bound in (6). This proves the desired estimate even
when $\sigma_L$ grows faster than any fixed power of $N$.

It remains to locate the translates of the set $P$. Giving every
centre as a separate element of $G$ could cost $F(j)L$ bits. The
next two subsections show how to specify many centres using one root
and a short list of differences.

\subsection{Exploring the two sides}\label{sec:bip}

The next step is to describe many points of $X\sqcup Y$ using only
a few elements of $G$. A single difference $g$ is useful wherever
two points satisfy $y=xg$. Once $x$ is known, following this edge
recovers $y$ without having to specify another group element. In the
small layers we will also be able to move cheaply within certain pieces
of the two sets. We model this by joining each piece internally.

\head{A connected component}
Suppose $n\ge64$ and partition $X\sqcup Y$ into $s$ nonempty pieces.
We claim that one can choose $O(j+\log(2s))$ cross differences so that
the following undirected graph has a component of size at least $n/4$.
Join each piece internally. For each listed $g$, also join every pair
$x,y$ on opposite sides with $x^{-1}y=g$, allowing either side to
contain $x$.

We first use a random sample of $O(j)$ labels to grow connected sets
from most starting points. We will then add one label at a time, each
time merging a positive fraction of the remaining components that
contain such a starting point. The sample serves only to prove the
existence of the list for a fixed pair $X,Y$. No colours are used.

\head{Refinement}
Form a row for each vertex $x$, with one entry for each vertex $y$ on
the opposite side. Its entry is the label $x^{-1}y$. There are $2n^2$
entries and at most $2jn$ labels, from $X^{-1}Y$ and $Y^{-1}X$.
We want every label to occur in relatively few rows. Split the entries
with any one label into batches of size $q=\floor{n/j}$, with at most
one smaller remainder. Give each batch its own refined label. Since
$q\ge n/(2j)$, the set $\calD$ of refined labels satisfies
\[
                |\calD|\le 2n^2/q+2jn\le 6jn .
\]
Each row still has $n$ distinct labels by cancellation, and each refined
label occurs in at most $n/j$ rows. Until the end of this subsection
we work with these refined labels.

Write $D(T)$ for the set of labels in the rows of a vertex set $T$.
Call $T$ \emph{rich} if $|D(T)|\ge tn/2$, where $t=|T|$. We want
to keep this inequality as we grow $T$. Call $y$ eligible if its row
contains at least $n/2$ labels outside $D(T)$. Such a $y$ lies outside
$T$, and adding it to a rich set preserves richness.

Suppose $T$ is rich and $1\le t<j/32$. Every ineligible row contains
more than $n/2$ labels of $D(T)$. Counting occurrences of these labels
in all rows bounds the number of ineligible vertices by
\[
             \frac{|D(T)|\,n/j}{n/2}\le \frac{2tn}{j}\le n/8 .
\]
Now look at the \emph{endpoints} of entries in the rows of $T$.
Deleting those with ineligible endpoints removes at most $tn/8$
entries, hence at most that many distinct labels. At least
$tn/2-tn/8\ge tn/4$ distinct labels therefore lead from $T$ to
eligible endpoints.

\head{One sample for all roots}
Select each member of $\calD$ independently with probability $64/n$.
For a root $x$, start with the rich set $T=\{x\}$. While $t<j/32$,
query an as yet unread label that leads from $T$ to an eligible
endpoint. If the label is selected, add one such endpoint to $T$.
Fix all tie choices in advance. Stop with success when $t\ge j/32$,
and with failure if no query is possible before then. The edges used
on successful queries keep $T$ connected. When $j\le32$ every root
already succeeds at the initial step.

Each root runs this procedure separately on the same sample, keeping
its own list of queries. To see the law of the answers for one fixed
root, append all unread coordinates in a fixed order after stopping.
The resulting sequence of answers determines the original sample.
Indeed the first query is fixed, and knowing the answers so far tells
us which coordinate to read next, including when to start the appended
list. Thus the map on bit strings is a bijection and preserves the
number of ones. Under the product law all strings with the same
number of ones have the same probability. Consequently the answers
in this adaptive order are again independent Bernoulli trials of
parameter $64/n$.

If the exploration stalls at size $t$, every label currently leading
to an eligible endpoint has already been queried. Hence at least
$q_t=\ceil{tn/4}$ queries have been made, with exactly $t-1$ positive
answers before stopping. For a given possible stall size $t$, let $Z$
count the positive answers in the first $q_t$ positions of the full
sequence. Stalling at $t$ implies $Z\le t-1$, so its probability is at
most
\[
 \Prb(Z\le t-1)\le 2^{t-1}\E 2^{-Z}
       =2^{t-1}(1-32/n)^{q_t}\le 2^{t-1}e^{-8t}.
\]
Summing this geometric bound over $t\ge1$ gives less than $1/64$.
By linearity of expectation at most $2n/64=n/32$ roots fail on
average, regardless of the dependence between roots. The expected
sample size is at most $(64/n)6jn=384j$. By Markov's inequality the
probability that either the number of failures exceeds $n/8$ or the
sample size exceeds $1000j$ is at most $1/4+384/1000<1$. Fix a sample
meeting both bounds.

\head{Merging components}
Let $V_+$ be the successful roots. Insert all edges of the sampled
labels, ignoring their direction, and join each piece internally.
Count only components meeting $V_+$, and let $h$ be their number.
Initially $1\le h\le s$. Each counted component $Q$ contains a rich
set $T$ of size $t\ge j/32$ from one successful exploration. This
remains true as further edges are added.

Suppose all counted components have size less than $n/4$. For each
such $Q$ discard from the rows of its $T$ all entries ending in $Q$
or at a failed root. The number of distinct labels still leading from
$Q$ to $V_+\setminus Q$ is at least
\[
        |D(T)|-t(|Q|+n/8)\ge tn/8\ge jn/256 .
\]
Count each of these labels once for its source component $Q$. As
$|\calD|\le6jn$, some label has at least $h/1536$ distinct source
components. Add all its edges. Each source is now joined to another
counted component, though several sources may have the same destination.

To account for this overlap, consider a new counted component containing
$a$ old counted components, $v$ of which were sources. Its contribution
to the decrease in $h$ is $a-1$. If $v>0$ then $a\ge2$, so
$a-1\ge a/2\ge v/2$. The bound $a-1\ge v/2$ also holds for $v=0$.
Summing gives a decrease of at least $h/3072$. The positive integer
$h$ starts at most $s$, so after $O(\log(2s))$ such steps some component
must have size at least $n/4$. Replacing each chosen batch by its
original difference can only add edges. This proves the claim.

\subsection{Recovering both covers}\label{sec:decode}

\head{From a component to two covers}
It suffices to reconstruct a set $Z'$ containing the large component.
Indeed, at least $n/8$ vertices of the component lie on one side.
For this argument call that side $X$, recording a swap if necessary,
and let $B$ be its intersection with the component. Choose $T_1\subseteq Y$
maximal subject to the sets $B^{-1}t$, $t\in T_1$, being pairwise
disjoint. They all lie in $X^{-1}Y$, so $|T_1||B|\le jn$ and
$|T_1|\le8j$. For every $y\in Y$, maximality gives
$b^{-1}y=(b')^{-1}t$ with $b,b'\in B$ and $t\in T_1$. Hence
$y=b(b')^{-1}t\in Z'(Z')^{-1}T_1$.

Repeat this argument using the full set $Y$ in place of $B$ and
centres in $X$. Since the disjoint sets $Y^{-1}t$ now have size $n$
and lie in $Y^{-1}X$, at most $j$ centres are needed. We obtain
\[
 Y\subseteq Z'(Z')^{-1}T_1=:Y',\qquad
 X\subseteq Y'(Y')^{-1}T_2=:X',\qquad |T_2|\le j.                 \tag{7}
\]
The encoder chose the second list using the true $Y$. The decoder
can use its superset $Y'$ in (7), and needs only $Z'$, the two lists
and the swap bit to recover the covers in their original order.
In particular $|Y'|\le8j|Z'|^2$ and $|X'|\le j|Y'|^2$.

Fix orders on $G$ and on all finite sets and lists used for indexing.
One group element costs $\ceil L$ bits, whereas one index in a set
of size polynomial in $n$ costs $O(\log n)$ bits. We include list
lengths and discard malformed records. For counting purposes it
suffices that every target has a record and that each record has
at most one decoded output.

\head{Large layers, $j>K\log n$}
Use the $2n$ singleton pieces in Section~\ref{sec:bip}. Send the
$O(j+\log n)$ original labels and one vertex of the large component.
Root a spanning tree there and list the remaining vertices with
parents preceding children. For each child send its parent's index,
a label index and a sign. A parent $z$ and a signed label $g^{\pm1}$
give the child $zg^{\pm1}$. This recovers the whole component as $Z'$.

There are at most $2n-1$ tree steps and $|Z'|\le2n$. Both covers
in (7) have polynomial size in $n$, so the two exact $n$-sets can
now be sent as lists of indices. Including both centre lists, the
total cost is at most
\[
      A_0\big((j+\log n)L+n\log n\big)
      \le A_0 jn\left(\frac{1+1/K}{C}+\frac1K\right)
\]
for an absolute $A_0$, since $n\ge CL$. Choose $K$ sufficiently large
and then $C$ sufficiently large to make this at most $jn/16$.

\head{Small layers, $j\le K\log n$}
Here a tree step for every vertex could cost too much. We first
reconstruct $P$, use it to group vertices into few pieces, and send
just one centre per piece of the large component along a tree.

Recover $I$ from the two prime-power codes in (6) and the list for
$J$ in Section~\ref{sec:encode}. Send the $r=O(j)$ lifts $v_i$ and
the integer budgets $\min\{\floor{N_i},n^2\}$. To check the cap,
fix any coset of $I$ meeting $P$ and take a shortest permitted word
whose value lies in it. If two prefixes gave the same coset, the
intervening block would be trivial in $G_0/I$. Deleting it
would preserve the final coset and could only decrease each letter
count. Thus all prefix cosets, including the empty prefix, are
distinct. Every prefix is permitted, so the length is less than
$|P|\le256nj^{30}\le n^2$ for all sufficiently large $n$ in these
layers. The decoder recovers $P$ by enumerating the capped words
and multiplying their values on the right by $I$. It needs no
description of $G_0$.

By Section~\ref{sec:struct}, some right translate $Pa$ contains
$B_0\subseteq X$ of size at least $n/F(j)$. On each side separately
choose a maximal disjoint family of sets $B_0^{-1}z$ with $z$ on
that side. The sets lie in $\D(X)$ on the first side and in
$X^{-1}Y$ on the second. Thus there are at most $(j^2+j)F(j)$
centres in total. As in (7), each side is covered by the corresponding
translates $B_0B_0^{-1}z$. Since $B_0\subseteq Pa$, we can enlarge
these to $D_0 z$, with $D_0=PP^{-1}$.

Assign each vertex to one covering translate on its own side.
In each nonempty piece choose a vertex $z_i$ as centre. Any other
vertex of that piece and $z_i$ both lie in the same $D_0 z$, so the
piece lies in $D_1 z_i$, where $D_1=D_0D_0^{-1}$. Enlarging $F$ as
before, the number $s$ of pieces satisfies $s\le F(j)$. In particular
$\log(2s)=O(j)$ and $s=n^{o(1)}$ uniformly in the small layers.

Section~\ref{sec:bip} gives a list of $O(j)$ original labels. Its
large component is a union of whole pieces because each is internally
connected. Contract these pieces and choose a rooted spanning tree
of the resulting component. Send the list of labels and the root
centre. For an edge from a parent piece $i$ to a child piece $\ell$,
the witnessing endpoints have the form $d z_i,e z_\ell$ with $d,e\in D_1$.
For some listed $g$ we have
\[
       (d z_i)^{-1}(e z_\ell)=g^{\pm1}
       \quad\Longrightarrow\quad z_\ell=e^{-1}d z_i g^{\pm1}.
\]
Thus the parent index, a signed label index and two indices in $D_1$
suffice for a tree step. The decoder forms $Z'=\bigcup_i D_1 z_i$
over the recovered centres. It needs neither the assignment to pieces
nor the sample used in the exploration. Since $|D_1|\le |P|^4\le n^8$
and $|Z'|\le s|D_1|$, this set and both covers in (7) have size
polynomial in $n$.

\subsection{The probability bound}\label{sec:probability}

\head{Uniform coding bound}
For a fixed small layer, let $s$ in the count below be the maximum
number of pieces needed, bounded by $F(j)$. In addition to the subgroup
codes we used $O(j)$ group elements for the lifts, labels, root and
two centre lists. Budgets and tree steps take $O(\log n)$ bits each.
Including lengths and rounding, the logarithm of the number of possible
ordered cover pairs is bounded by
\[
 O\big((j+\log(2C))\lo+(1+s+j)\log n\big)
      \le \big(O((1+\log(2C))/C)+o(1)\big)jn .                    \tag{8}
\]
Indeed $\lo\le n/C$, and $(1+s+j)\log n=o(n)$ uniformly for fixed
$K,C$. Strings of length at most $b$ have fewer than $2^{b+1}$
possibilities. Increasing $C$ makes (8) at most $jn/64$ for large $N$.

It remains to count the demands within one pair of covers. For
moderately large $j$ we will describe $X,Y$ exactly, at a cost
of order $n\log(2j)$. For bounded $j$ we will instead describe just
enough cross differences to apply (3).

\head{Inside a cover}
Take $U=X$ or $Y$ in a small layer. Fix $v=\ceil{n^{2/3}}$ distinct
origins in $U$ and sample each element of $\D(U)$ independently at
rate $n^{-1/3}$. For $x\in U$ the $v$ labels $a^{-1}x$ from the
origins $a$ are distinct. The number $Z_x$ sampled has mean
$\mu=vn^{-1/3}$. As in the exploration,
\[
 \Prb(Z_x<\mu/2)\le 2^{\mu/2}\E 2^{-Z_x}
       =2^{\mu/2}(1-n^{-1/3}/2)^v\le (2/e)^{\mu/2}.
\]
The union bound over $U$ gives $n(2/e)^{\mu/2}=o(1)$. The expected
sample size is at most $j^2n^{2/3}$ since $|\D(U)|\le j^2 n$.
By Markov's inequality we can therefore fix a sample of at most
$4j^2 n^{2/3}$ labels for which every $x\in U$ has $Z_x\ge\mu/2$.

Send the origins and, for each sampled label, one representing pair
of points of $U$, all as indices in the known cover. This costs
$O_K((1+j^2)n^{2/3}\log n)=o(n)$ bits uniformly in these layers.
The decoder forms every product $ag$ of an origin and a sampled
label, keeping points occurring at least $\mu/2$ times. This retains
all of $U$. Since each pair contributes to just one point, the
number retained is at most
\[
                  \frac{4v j^2 n^{2/3}}{\mu/2}=8j^2 n .
\]
Thus the final choice of $U$ has at most
$\binom{8j^2n}{n}\le (8ej^2)^n\le(24j^2)^n$ possibilities.

\head{Order of choices}
Fix $K$ as in Section~\ref{sec:decode}, then an integer $u$ so large
that $2\log(24j^2)\le j/32$ for every $j\ge u$. Now take $C_0$
large enough for the large-layer cost and (8), requiring also that
(8) be at most $n/32$ when $j<u$. This last requirement is possible
because $u$ is fixed and $(1+\log(2C))/C\to0$. Leave slack in these
choices, then for each fixed $C\ge C_0$ take $N$ sufficiently large
to absorb the vanishing terms and ensure $K\log n\ge u$.

For $u\le j\le K\log n$ the log count of exact pairs is at most
\[
             jn/64+2n\log(24j^2)+o(n)\le jn/8 .
\]
For $j>K\log n$ the direct tree code already gave $jn/16$.
Keep only disjoint pairs in the given layer. Each demands a single
colour on at least $jn/2$ nonidentity differences. By (3), for each
$j\ge u$ the probability of any such demand being met is at most
$2^{jn/8}2^{1-jn/4}=2^{1-jn/8}$.

\head{Smallest layers}
For $j<u$ fix a set $A$ of $v=\ceil{\sqrt n}$ origins in $X$. We
claim that some $E\subseteq Y$ of size at most $v$ satisfies
$|A^{-1}E|\ge n/2$. Start with $E$ empty. While $|A^{-1}E|<n/2$,
each origin has more than $n/2$ labels to $Y$ outside $A^{-1}E$.
There are therefore more than $vn/2$ pairs giving fresh labels.
Averaging over endpoints gives a $y\in Y$ with more than $v/2$
such pairs. Their labels are distinct by cancellation at $y$,
so adjoining $y$ increases $|A^{-1}E|$ by more than $v/2$.
At most $v$ steps suffice since $v^2\ge n$.

If $X^{-1}Y$ is monochromatic, so is $A^{-1}E$. Inside the two
covers we need only record $A,E$, at cost $O(\sqrt n\log n)=o(n)$.
Keep only disjoint witnesses with at least $n/2$ distinct cross
differences. By (8) and (3), each of these layers contributes at most
\[
                2^{n/32+o(n)}2^{1-n/4}\le 2^{1-n/8}.
\]
Summing over the layers gives (1). All decoded demands are fixed
before the colour bits are tested. The auxiliary samples merely
establish that each target has a description. We never sum over
exploration histories, subgroups $H$ to be recoloured or prescriptions
on them. The reduction at the start of this section therefore gives
both conclusions on the same outcome.

This completes the proof of Proposition~\ref{sim}. \hfill$\square$

\section{Independent inverse orbits}\label{sec:iid}
We now give each nonidentity inverse orbit an independent fair bit.
For a fixed set \(U\) of size at least two, let \(q(U)\) be the number
of orbits in \(\Delta(U)\setminus\{1\}\). Each orbit accounts for at
most two differences, and just two assignments make all these bits equal.
Consequently
\[
 \Pr(U\text{ bad})=2^{1-q(U)}
              \le 2^{3/2-|\Delta(U)|/2}.                              \tag{9}
\]
Every subset of a bad set is bad. Thus, to prove Theorem~\ref{th}, it
suffices to exclude bad sets \(A\) of size \(m=C\ell\).

To see what count we need, consider sets with
\((j-1)m<|\Delta(A)|\le jm\), where \(j\ge2\). Each has at least
\(jm/2\) differences. By (9), even \(2^{jm/8}\) such sets would
contribute at most \(2^{3/2-jm/8}\) to the probability of failure.
For large \(j\) an existing counting theorem suffices. As \(j\)
decreases, we first locate \(A\) in a small set, called a container,
and then count the possibilities inside it. For bounded \(j\) we can
save more by counting only a subset of \(A\) that still has many
differences. We call this subset a witness.

The main cost in describing the container is specifying the locations
of several translates in \(G\). The next lemma lets us recover many
of these locations from one of them. We adapt the exploration of
\cite{cfpy} and the description of translates in \cite{sn}.

\subsection{Connecting a partitioned set}
This is the one-set version of Section~\ref{sec:bip}. We include
the details to make the independent argument self-contained at this
step. We now read differences from the square array \(A\times A\),
so there are \(m\) rows and at most \(jm\) original labels.

\begin{lemma}\label{merge}
Suppose \(A\) is an \(m\)-set, \(m\ge64\), partitioned into \(s\ge1\)
nonempty pieces, and \(|\Delta(A)|\le jm\), with \(1\le j\le m\) integral.
There is a list of \(O(j+\log(2s))\) differences such that the following
undirected graph has a component \(B\) of size at least \(m/4\).
Join all pairs within each piece. For every listed \(g\), also join \(x\)
to \(y\) whenever \(x^{-1}y=g\).
\end{lemma}

\begin{proof}
We first choose \(O(j)\) differences so that most vertices belong to
components from which many distinct labels are available. We then use
the partition to reduce the number of these components to at most \(s\).
Each further choice will merge a fixed fraction of them until one is
large enough.

\head{Refining the labels}
Form the array with entry \(x^{-1}y\) in row \(x\), column \(y\) of
\(A\times A\), including the diagonal. A frequent difference could
occur in all \(m\) rows. To limit its multiplicity, divide the occurrences
of each difference into batches of \(\floor{m/j}\), with at most one
smaller batch. Give every batch a distinct refined label. Their set
\(\calD\) satisfies
\[
 |\calD|\le \frac{m^2}{\floor{m/j}}+|\Delta(A)|\le 3jm,
\]
since \(\floor{m/j}\ge m/(2j)\). Each refined label occurs in at most
\(m/j\) rows, and each row still has \(m\) distinct labels by cancellation.
For \(T\subseteq A\), write \(D(T)\) for the set of refined labels in
the rows of \(T\). Call \(T\) rich if \(|D(T)|\ge |T|m/2\).

\head{Growing a rich set}
Suppose \(T\) is rich and \(1\le t=|T|<j/32\). Call \(y\) eligible if
its row contains at least \(m/2\) labels outside \(D(T)\). Then \(y\)
lies outside \(T\) and \(T\cup\{y\}\) is rich. Each ineligible row
contains more than \(m/2\) entries from \(D(T)\), and there are at
most \(|D(T)|m/j\) such entries in the entire array. Hence the number
of ineligible vertices is at most
\[
                     2|D(T)|/j\le 2tm/j\le m/8 .
\]
Delete the columns of those vertices from the rows of \(T\). This
removes at most \(tm/8\) entries, so at least \(tm/2-tm/8\ge tm/4\)
distinct labels lead from \(T\) to eligible vertices.

\head{A common sample}
Independently select each refined label with probability \(p=64/m\).
For each root \(x\in A\) separately, start with \(T=\{x\}\), which is
rich. While \(|T|<j/32\), query a previously unexamined label leading
from \(T\) to an eligible vertex \(y\). Use fixed orders to choose the
label and one such endpoint. If the label was selected, adjoin \(y\)
to \(T\). The selected edges therefore connect \(T\) to \(x\).
The root succeeds on reaching \(|T|\ge j/32\), possibly at the start.
It fails if no further query is possible before then.

For a fixed root the next label is determined by earlier answers and
has a fresh independent selection bit. After stopping, read all remaining
bits in a fixed order. This gives a sequence of independent Bernoulli
trials of parameter \(p\) for that root. Other roots use the same
sample, each keeping its own record of queries.

If the exploration fails at size \(t\), it has queried every label
currently leading to an eligible vertex, hence at least
\(n_t=\ceil{tm/4}\) labels. Exactly \(t-1\) queries succeeded before
the stop. Thus failure at \(t\) implies that the first \(n_t\) trials
contain at most \(t-1\) successes. For their success count \(Z\),
Markov's inequality gives
\[
 \Pr(Z\le t-1)\le 2^{t-1}\E 2^{-Z}
        =2^{t-1}(1-p/2)^{n_t}\le 2^{t-1}e^{-8t}.
\]
Summing over \(t\ge1\) gives \(e^{-8}/(1-2e^{-8})<1/64\).
By linearity of expectation at most \(m/64\) roots fail on average,
and the expected sample size is at most \(3jmp=192j\). The probability
of more than \(m/8\) failures or more than \(400j\) selected labels
is at most \(1/8+192/400<1\). Fix a sample obeying both bounds.

\head{Merging components}
Add all selected edges without orientation and join each piece
internally. Let \(R\) denote the successful roots. Count only components
meeting \(R\), of which there are at most \(s\). Each contains the
rich set reached from one of its successful roots. This remains true
after any further edges are added.

Suppose all \(h\) counted components have size below \(m/4\). In one
such component \(B'\), take a rich set \(T\) of size at least \(j/32\).
The vertices outside \(R\setminus B'\) lie in \(B'\) or among the
at most \(m/8\) failures. As in the column deletion above, the number
of labels from \(T\) into \(R\setminus B'\) is at least
\[
 |D(T)|-|T|\,|A\setminus(R\setminus B')|
       \ge |T|(m/2-m/4-m/8)\ge jm/256.
\]
Count each label once per source component. Averaging over at most
\(3jm\) labels gives one with crossings from at least \(h/768\)
different sources. Add all its edges.

Several crossings may merge the same components. To count the actual
decrease, consider a new counted component containing \(a\) old counted
components, \(v\) of which were sources. Its contribution to the
decrease is \(a-1\). If \(v>0\), the endpoint of a crossing belongs to
a different old counted component, so \(a\ge2\) and \(a-1\ge a/2\ge v/2\).
The bound \(a-1\ge v/2\) also holds for \(v=0\). On summing, \(h\)
decreases by at least \(h/1536\). Since \(h\) starts at most \(s\)
and stays positive, after \(O(\log(2s))\) choices some component has
size at least \(m/4\). Replacing each refined label by its original
difference only adds edges.
\end{proof}

\subsection{A tree of pieces}
Set \(T=\floor{\log\ell}\) and fix an absolute constant \(K\ge1\).
Assume (I) and take \(m=C\ell\) for a fixed integer \(C\ge1\).
Throughout this subsection \(1\le j\le KT\) is integral,
\(|A|=m\) and \(|\Delta(A)|\le jm\).

\begin{prop}\label{container}
Under (I), such sets \(A\) are covered by a family of at most
\(2^{a(j+\log(2C))\ell}\) containers, each of size at most \(L^{12}\).
Here \(a\) depends only on \(b,K\), and \(N\) is sufficiently large in terms
of \(b,K,C\). Each target lies wholly in one container.
\end{prop}
\begin{proof}
We construct a description from which one can recover a set containing
\(A\). Fix an ordering of \(G\) throughout, so that a group element
costs \(\ceil L\) bits and any known finite subset inherits an ordering.

\head{A common set of translates}
We recall the reduction of \cite[Lemma 2.1]{sn} with the present
parameters. The popular products argument of Section~\ref{sec:struct}
applies with \(n=m\) and with \(j\) here as the bound on
\(|\Delta(A)|/m\). Explicitly, put \(\rho=1/(2j)\) and let
\[
 f(g)=|\{(a,b)\in A^2:ab^{-1}=g\}|,\qquad S=\{g:f(g)\ge\rho m\}.
\]
The identity \(ab^{-1}=cd^{-1}\) is equivalent to
\(c^{-1}a=d^{-1}b\), so Cauchy--Schwarz gives
\(\sum_g f(g)^2\ge m^4/|\Delta(A)|\ge m^3/j\).
Outside \(S\) the contribution is at most \(\rho m\sum_g f(g)=\rho m^3\).
As \(f\le m\), this gives \(|S|\ge \rho m\). Also \(1\in S=S^{-1}\).

For each product in \(S^i\) fix one factorisation and represent its
factors in all possible ways as \(a_k b_k^{-1}\). The record
\[
             (a_1,b_1^{-1}a_2,\ldots,b_{i-1}^{-1}a_i,b_i)
\]
recovers the product by multiplying the first \(i\) entries and then
the inverse of the last. Its fixed factors and \(a_1\) now determine
\(b_1\), then \(a_2\) from the first intervening difference, and so on.
For \(SA\) the analogous record is \((a_1,b_1^{-1}a)\) with \(a\in A\).
Thus
\[
 |S^i|(\rho m)^i\le m^2(jm)^{i-1},\qquad |SA|\rho m\le m(jm).
\]
In particular \(|S^i|\le 2^imj^{2i-1}\) and \(|SA|\le2mj^2\).

Put \(R=S^2\). Choose a maximal disjoint family \(Sx\) with centres
\(x\in X\subseteq A\). Every \(Sa\), \(a\in A\), meets one of these,
giving \(A\subseteq RX\) and \(|X|\le |SA|/|S|\le4j^3\).
Similarly a maximal disjoint family of \(zS\) with centres
\(z\in Z_0\subseteq S^4\) gives \(R^2\subseteq Z_0R\) and
\(|Z_0|\le |S^5|/|S|\le64j^{10}\). Adjoining inverses and \(1\) gives a
symmetric covering set inside \(R^3\) of size at most \(129j^{10}\).
Thus \(R\) is a \(129j^{10}\)-approximate group and
\(|R^4|=|S^8|\le256mj^{15}\).

Apply \cite[Theorem 1.1(1) and \S2.2]{gupta} as in \cite[\S2]{sn}.
By inverting the cover we obtain \(R\subseteq PW^{-1}\), where
\(P=P^{-1}\subseteq R^4\) consists of words in \(r\) generators and
their inverses, multiplied on the right by a subgroup \(I\) normalised
by those generators. Each index has its own length budget, counting
both signs together. For absolute \(c,d\),
\[
             I\subseteq P,\qquad r+\log(2|W|)\le c(\log(2j))^d .
\]
Since \(A\subseteq PW^{-1}X\), assign each element to one of the
covering right translates and discard empty pieces. For each piece
\(A_i\subseteq Pz_i\) choose a centre \(a_i\in A_i\). Writing
\(x=pz_i\) and \(a_i=p'z_i\) gives \(xa_i^{-1}=p(p')^{-1}\), so
\[
        A_i\subseteq D a_i,\qquad D=PP^{-1},\qquad s\le4j^3|W|,
\]
where \(s\) counts the pieces. We have
\(|P|\le256C\ell(KT)^{15}\le L^2\) eventually, hence \(|D|\le L^4\).
Also \(\log(2s)=O(j)\) since \((\log(2j))^d=O(j)\), while
\(\log(2s)=o(\log L)\) uniformly since \(j\le KT\).
The first estimate controls how many differences we will need.
The second controls how many pieces the tree may have.

\head{Describing \(D\)}
Hypothesis (I) enters at this point. Starting at the trivial subgroup,
adjoin generators of \(I\) one at a time, insisting on strict increases
until reaching \(I\). Each step at least doubles the order. Record the
last subgroup of order at most \(L\) by its index among at most \(N^b\)
possibilities. If \(|I|>L\), record the next generator and all subsequent
ones. After crossing \(L\), there are at most \(\log(256Cj^{15})\)
further steps since \(|I|\le256C\ell j^{15}\). This recovers \(I\)
at a cost of \(O_b((j+\log(2C))L)\) bits.

Record also the \(r=O(j)\) generators defining \(P\) and their integer
budgets rounded down and capped at \(\floor{L^2}\). To see why the cap
suffices, work modulo \(I\) in the subgroup generated by \(I\) and
these generators. In any coset represented in \(P\), take a shortest
permitted word. Its prefix cosets, including the empty prefix, are all
distinct. If two agreed, deleting the intervening segment would preserve
the coset and could only reduce the letter counts. Every prefix itself
is permitted, so there are at most \(|P|\) prefix cosets. Thus the word
has length less than \(L^2\). Enumerating the capped words and multiplying
by \(I\) recovers \(P\), hence \(D\), at an additional cost of
\(O(j(L+\log L))\) bits.

\head{Recovering the centres along a tree}
Storing every \(a_i\) separately would cost up to \(s\ceil L\) bits.
Instead, apply Lemma~\ref{merge} and store the resulting
\(O(j+\log(2s))=O(j)\) group elements. Each piece is connected, so
the component \(B\) of size at least \(m/4\) is a union of whole pieces.
Contract these pieces, choose a rooted spanning tree of the resulting
connected graph and store the root centre. For an edge from parent
\(i\) to child \(k\), there are endpoints \(d a_i\) and \(d'a_k\)
with \(d,d'\in D\) and a listed \(g\) such that
\[
        (d a_i)^{-1}(d'a_k)=g^{\pm1},
        \qquad\text{hence}\qquad a_k=(d')^{-1}d\,a_i g^{\pm1}.
\]
The sign accounts for traversing an undirected edge in either direction.
Number the pieces in an order with parents before children. For each
child it now suffices to give its parent index, two indices in \(D\)
and a signed index in the list. Since \(|D|\le L^4\) and \(s=L^{o(1)}\),
all tree entries together cost \(O(s\log L)=o(L)\) bits. The recovered
centres give a set \(Z=\bigcup_i D a_i\), with the union over the tree,
such that \(B\subseteq Z\) and \(|Z|\le sL^4\).

\head{Covering the rest of \(A\)}
Choose a maximal \(X'\subseteq A\) for which the sets \(B^{-1}x\),
\(x\in X'\), are disjoint. They all lie in \(\Delta(A)\) and have
size \(|B|\), whence \(|X'|\le jm/|B|\le4j\). Record these centres
in full. For every \(a\in A\), maximality gives
\(b_1^{-1}a=b_2^{-1}x\) for some \(b_1,b_2\in B\) and \(x\in X'\).
It follows that
\[
          A\subseteq BB^{-1}X'\subseteq ZZ^{-1}X',
          \qquad |ZZ^{-1}X'|\le4js^2L^8\le L^{12}
\]
for sufficiently large \(N\). The last set is our container. Its
construction needs only \(Z\) and \(X'\), so the description omits
all membership lists for the pieces and for \(B\).

Including lengths, the total cost is \(O_{b,K}((j+\log(2C))L)\) bits.
There are fewer than \(2^{v+1}\) binary strings of length at most \(v\).
Keeping only descriptions giving sets of size at most \(L^{12}\) and
using \(L\le2\ell\) proves the asserted count.
\end{proof}

\subsection{Counting witnesses and targets}
\begin{proof}[Proof of Theorem~\ref{th}]
We first fix \(K\) by
handling \(j>KT\), then choose a constant \(u\) separating two
ways of counting inside containers. We will take \(C\) sufficiently
large after fixing these cutoffs.

\head{Large doubling}
By \cite[Theorem 1.2]{cfpy}, applied after inversion if necessary,
the number of \(m\)-sets with \(|\Delta(A)|\le jm\) is at most
\(N^{O(j+\log m)}(O(j))^m\). Since \(j\le m\) and
\(\log m=\log C+\log\ell\le 2T\) eventually for each fixed \(C\),
the logarithm of this count is at most
\[
                       c_1(j+T)L+c_1mT
\]
for an absolute \(c_1\). Fix an integer \(K\ge32(c_1+1)\) and require
\(C\ge64(c_1+1)\). If \(j>KT\), dividing this last bound by \(jm\)
gives at most
\[
       \frac{2c_1}{C}\left(1+\frac1K\right)+\frac{c_1}{K}\le\frac18
\]
since \(L\le2\ell\). This fixes \(K\) in Proposition~\ref{container},
and hence fixes \(a=a(b,K)\) independently of \(C\).

\head{Counting inside one container}
We need a count that works for the full set and also for a shorter
witness. Fix \(Y\subseteq G\) with \(|Y|\le L^{12}\), take integers
\(\ell\le h\le m\) and \(1\le k\le KT\), and put \(\lambda=2048T\).
We have \(64\lambda^2\le h\le2^\lambda\) for sufficiently large \(N\).
The number of \(h\)-sets \(U\subseteq Y\) with \(|\Delta(U)|\le kh\)
is at most
\[
       |Y|^{\floor{h/\lambda}+512k\lambda^2}(96k)^h
              \le 2^{h/64+\ell}(96k)^h .                              \tag{10}
\]

To prove this, follow the sampling argument of \cite[Lemma 6.1]{sn}.
The aim is to describe a set of \(O(kh)\) candidates containing \(U\).
Choose \(V\subseteq U\) of size \(v=\floor{h/\lambda}\) and sample
a set \(F\subseteq\Delta(U)\) by independent inclusion with probability
\(p=64\lambda^2/h\). For each \(x\in U\) the \(v\) labels \(y^{-1}x\)
with \(y\in V\) are distinct. Their sampled count \(Z_x\) therefore
satisfies
\[
        \E 2^{-Z_x}=(1-p/2)^v\le e^{-pv/2}\le e^{-16\lambda},
\]
using \(v\ge h/(2\lambda)\). By Markov's inequality and a union bound,
\[
 \Pr(\text{some }Z_x<10\lambda)
       \le h\,2^{10\lambda}e^{-16\lambda}
       \le (2^{11}e^{-16})^\lambda<1/4.
\]
Also \(\E|F|\le64k\lambda^2\), so with probability at least \(3/4\)
we have \(|F|\le256k\lambda^2\). Fix a sample satisfying both
requirements.

Record the \(v\) elements of \(V\) and, for each label in \(F\), a
pair of elements of \(Y\) representing it. Pad the list of pairs to
length \(256k\lambda^2\) by repetition and discard duplicate labels
when recovering \(F\). This accounts for the power of \(|Y|\) in (10).
Now retain all points of \(Y\) occurring at least \(10\lambda\) times
among the products \(yg\), \((y,g)\in V\times F\). These include every
\(x\in U\) since \(x=y(y^{-1}x)\). Their number is at most
\[
          \frac{|V||F|}{10\lambda}
          \le\frac{(h/\lambda)256k\lambda^2}{10\lambda}\le32kh.
\]
There are at most \(\binom{32kh}{h}\le(32ek)^h\le(96k)^h\)
ways to choose \(U\) among them.
Finally \(12\log L\le24T\) eventually, so the logarithm of the cost
of recording \(V\) is at most \(24Th/\lambda\le h/64\). The pairs
cost \(O(k\lambda^2\log L)=O_K(T^4)=o(\ell)\) bits. This proves (10).

\head{Intermediate doubling}
Fix an integer \(u\ge2\) large enough that \(\log(96j)\le j/16\)
for all \(j\ge u\). Increase the lower bound on \(C\) so that
\[
           a(u+\log(2C))+1\le C/32,\qquad \log(96uC)\le C/16 .
\]
Both hold for all sufficiently large \(C\) because \(a\) and \(u\)
are already fixed. Take any such \(C\) and then \(N\) sufficiently
large in terms of \(b,C\).

For \(u\le j\le KT\), use Proposition~\ref{container} and apply (10)
with \(h=m\), \(k=j\) inside every container. The log count of
\(m\)-sets with \(|\Delta(A)|\le jm\) is at most
\[
  [a(j+\log(2C))+1]\ell + m/64 + m\log(96j)
     \le jm/32+m/64+jm/16\le jm/8 .
\]
Indeed the bracket is at most \(j/u\) times its value at \(u\).
For every \(A\) with \(|\Delta(A)|>um\), put
\(j=\ceil{|\Delta(A)|/m}\), so \(u<j\le m\).
The large and intermediate estimates, together with (9) and
\(|\Delta(A)|> (j-1)m\ge jm/2\), bound the probability of a bad set
in each such layer by \(2^{3/2-jm/8}\).

\head{Bounded doubling}
When \(|\Delta(A)|\le um\), the factor \((96u)^m\) in (10) can exceed
the saving from (9). We reduce its exponent by finding a witness
\(U\subseteq A\) with \(|U|=\ell\) and \(|\Delta(U)|\ge3m/4\).

Start with one point. Suppose the set \(U_i\) of \(i\) points chosen
so far has fewer than \(3m/4\) differences. For each \(x\in U_i\),
the \(m\) differences \(x^{-1}y\) with \(y\in A\) are distinct, so
more than \(m/4\) lie outside \(\Delta(U_i)\). Summing over \(x\)
and averaging over \(y\) gives a \(y\) with at least \(i/4\) new
differences. These are distinct for this fixed \(y\), and \(y\)
necessarily lies outside \(U_i\). Adjoin it. If the threshold has
not been reached earlier, the gain by step \(\ell\) is at least
\[
                 \sum_{i=1}^{\ell-1}i/4
                    =\ell(\ell-1)/8\ge3m/4,
\]
since \(m=C\ell\) and \(C\) is fixed. If it is reached earlier, pad
the witness with arbitrary remaining elements of \(A\).

Use the containers for \(A\) with parameter \(j=u\). Inside one such
container the witness satisfies \(|\Delta(U)|\le um=uC\ell\).
Thus (10) applies with \(h=\ell\), \(k=uC\), since \(uC\le KT\)
eventually. The logarithm of the total number of witnesses is at most
\[
   [a(u+\log(2C))+1]\ell+\ell/64+\ell\log(96uC)
                 \le m/32+\ell/64+m/16\le m/8 .
\]
Every bad \(A\) in this range gives a bad witness. Counting just the
witnesses with at least \(3m/4\) differences, (9) gives a total
probability at most \(2^{m/8}2^{3/2-3m/8}=2^{3/2-m/4}\).
All the containers and candidate witnesses can be listed before the
colour bits are chosen. Summing this bound and the at most \(m\)
remaining layer bounds gives
\[
 \Pr(M(G,c)\ge m)\le (m+1)2^{3/2-m/8}
                     \le4(m+3)2^{-\floor{m/8}}.
\]
\end{proof}

\section{The threshold for abelian and linear groups}\label{sec:families}
We keep the independent inverse-orbit bits of Theorem~\ref{th}.
For both families the upper bound will follow by counting subgroups
of order at most $L$. For the converse we look inside a single
elementary abelian subgroup. If its rank is $r$, the following lemma
gives a clique of order comparable to $r\log r$. It is important that
the prime may change from one group to the next.

\subsection{A box over a varying prime}
\begin{lemma}\label{uniform}
Suppose $G$ contains an additive copy of $\F_p^r$. For every sufficiently
large $r$, uniformly over primes $p$, the probability of having no clique of
size at least $r\log r/80$ is at most $p^{-r/2}/(1-p^{-r/2})$.
The same bound holds for independent sets.
\end{lemma}
\begin{proof}
On restriction to a subgroup, each inverse orbit is still a whole
orbit of the original group. Thus the induced graph on $\F_p^r$ has
independent fair bits indexed by the pairs $\{x,-x\}$ for $x\ne0$,
with singletons allowed. We work in this additive group throughout.

\head{Choosing the set}
We want many points whose pairwise differences require few bits.
A subspace of dimension $k$ has this property, but its size jumps
by a factor of $p$ when $k$ increases by one. We fill just part of
the last coordinate to keep the size within a constant factor of
our target. Put
\[
 m_0=\floor{r\log r/32},\qquad
 k=\ceil{\log_p m_0},\qquad u=p^{k-1},\qquad t=\floor{m_0/u}.
\]
For $r\ge 2^{32}$ we have $r\le m_0\le r^2$, whence
$1\le k\le 2\log r+1\le r/8$. Since $u<m_0\le pu$, we have
$1\le t\le p$. In $\F_p^k$ take
\[
 B=\F_p^{k-1}\times\{0,\ldots,t-1\}.
\]
The inequalities $tu\le m_0<(t+1)u\le2tu$ give
$|B|>m_0/2\ge r\log r/80$. The last coordinates of $B-B$ are
the residues of the consecutive integers from $1-t$ to $t-1$, so
\[
                    |B-B|=u\min(p,2t-1)\le 2m_0.
\]
When $m_0=p^k$ we have $t=p$ and the box is a whole space.
When $t=1$ it lies in a proper subspace. The argument below counts
linear injections of the ambient space in either case.

\head{The second moment}
Let $\mathcal I$ be the set of linear injections
$\phi\colon\F_p^k\to\F_p^r$. Write $S_\phi$ for the set of orbits
of the nonzero elements of $\phi(B-B)$. Then $\phi(B)$ is a clique
exactly when all bits in $S_\phi$ are one, an event denoted by $E_\phi$.
Every injection preserves equality and negation, so $s=|S_\phi|$ is
independent of $\phi$. If $Z$ counts the successful injections, then
\[
 \E Z=|\mathcal I|2^{-s},\qquad
 \Pr(E_\phi\cap E_\psi)=2^{-|S_\phi\cup S_\psi|}
                        =2^{-2s+|S_\phi\cap S_\psi|}.
\]
Summing over ordered pairs and dividing by $(\E Z)^2$ gives
\[
 \frac{\mathrm{Var}(Z)}{(\E Z)^2}
    =\E_{\phi,\psi}\bigl(2^{|S_\phi\cap S_\psi|}-1\bigr),
\]
where the injections on the right are independent and uniform.
The formula includes pairs giving the same box.

Write $i=\dim(\im\phi\cap\im\psi)$. Both images contain the negative
of each of their elements. Thus every common orbit has a nonzero
representative in the intersection, and distinct orbits use distinct
representatives. Together with the size bound on $B-B$ this gives
\[
                 |S_\phi\cap S_\psi|\le\min(p^i-1,2m_0).
\]
In particular $i=0$ contributes zero to the variance ratio.

\head{How often the images meet}
Fix $\phi$. The image of $\psi$ is uniform over the $k$-dimensional
subspaces since each admits the same number of ordered bases.
For $1\le a\le k$, an ordered independent $a$-tuple in an
$n$-dimensional space can be chosen in
$\prod_{v=0}^{a-1}(p^n-p^v)$ ways, by avoiding the span at each step.
All such tuples in $\F_p^r$ have the same chance of lying in $\im\psi$,
since a change of basis carries any one to any other. Dividing the
number of tuples in a $k$-space by their total number therefore gives
the probability for one fixed tuple. If $i\ge a$, some tuple from
$\im\phi$ lies in $\im\psi$. There are at most $p^{ka}$ candidates, so
\[
 \Pr(i\ge a)\le p^{ka}\prod_{v=0}^{a-1}
  \frac{p^k-p^v}{p^r-p^v}
 \le p^{ka}p^{a(k-r)}=p^{-a(r-2k)}.
\]
The second inequality uses $(p^k-p^v)/(p^r-p^v)\le p^{k-r}$.

\head{Balancing the two estimates}
To compare the number of shared bits with this probability, we need
a bound linear in $a$. We claim that
\[
                      k\min(p^a,2m_0)\le2am_0.
\]
For $a=k$ use the second term in the minimum. For $a<k$ the sequence
$p^j/j$ is nondecreasing for $j\ge1$, since $pj\ge j+1$. Hence
\[
 \frac{k p^a}{a}\le\frac{k}{k-1}p^{k-1}\le2u<2m_0.
\]
As $k\log p\ge\log m_0\ge\log r$, at $i=a$ the overlap is at most
\[
             \frac{2am_0}{k}\le\frac{ar\log r}{16k}
                               \le\frac{ar\log p}{16}.
\]
Thus the factor $2^{|S_\phi\cap S_\psi|}$ is at most $p^{ar/16}$.
Using $\Pr(i=a)\le\Pr(i\ge a)$ and $k\le r/8$, Chebyshev's inequality
now gives
\[
 \Pr(Z=0)\le\frac{\mathrm{Var}(Z)}{(\E Z)^2}
 \le\sum_{a=1}^k p^{-a(r-2k)+ar/16}
 \le\sum_{a\ge1}p^{-ar/2}
 =\frac{p^{-r/2}}{1-p^{-r/2}}.
\]
Absence of a clique of the stated size forces $Z=0$. Interchanging
the two bit values preserves their joint law and gives the assertion
for independent sets.
\end{proof}

\subsection{Abelian groups}\label{sec:abelian}
\begin{proof}[Proof of Theorem~\ref{abel}]
The same integer controls the number of choices for an embedding
into $G$ and the rank available in Lemma~\ref{uniform}. To see this,
write the invariant factor decomposition as
\[
 G\simeq C_{n_1}\times\cdots\times C_{n_s},
 \qquad 1<n_1\mid n_2\mid\cdots\mid n_s,
\]
where $C_n$ is cyclic of order $n$. One generator per factor suffices.
For any prime $p\mid n_1$, the quotient $G/pG$ is $\F_p^s$, so every
generating set has at least $s$ elements. Thus $s=r(G)=r$.
Each factor also has exactly $p$ elements killed by $p$, giving
an actual subgroup $G[p]\simeq\F_p^r$. We will use this subgroup
for the lower bound.

\head{Sufficiency}
Fix an abelian group $H$ of order $h$ and write it as a product
of cyclic groups of orders $m_j$. A homomorphism from $C_{m_j}$
to $C_n$ is determined by an element killed by $m_j$, of which
there are $\gcd(m_j,n)$. Therefore
\[
 |\Hom(H,C_n)|=\prod_j\gcd(m_j,n)\le\prod_j m_j=h,\qquad
 |\Hom(H,G)|\le h^r.
\]
This counts every subgroup isomorphic to $H$ at least once, since
each occurs as the image of an embedding.

If $h=\prod_{\ell\mid h}\ell^{e_\ell}$, with $\ell$ running over
primes, the isomorphism type of $H$ is specified by a partition of
each $e_\ell$. There are at most $2^{e_\ell}$ such partitions, since
even ordered compositions can be specified by cuts between successive
ones in a row of $e_\ell$ ones. The total number of types is at most
$\prod_{\ell\mid h}2^{e_\ell}\le h$, also valid for $h=1$. Hence
\[
          s_L(G)\le\sum_{h\le L}h^{r+1}\le L^{r+2}.
\]
If $r=O(L/\log L)$, then $\log s_L(G)\le(r+2)\log L=O(L)$.
This gives (I) with a fixed exponent along the sequence, so
Theorem~\ref{th} yields the required bound with high probability.

\head{Necessity}
If the rank condition fails, choose a subsequence on which
$r\log L/L\to\infty$. Eventually $L/\log L\le r\le L$, the upper
bound following from $p^r\le |G|$. Taking logarithms shows that
$\log r/\log L\to1$. Consequently
\[
              \frac{r\log r}{L}
           =\frac{r\log L}{L}\frac{\log r}{\log L}\longrightarrow\infty.
\]
For each fixed $C$ the clique size in Lemma~\ref{uniform} eventually
exceeds $CL$. The failure probability tends to zero since $r\to\infty$,
even if the prime chosen above varies. Thus $M/L\to\infty$ in
probability along this subsequence, ruling out any single $C$ for
the full sequence.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{q}]
For $D_n=\operatorname{lcm}(1,\ldots,2^{2^n})$ and
$G_n=(\Z/D_n\Z)^n$, the decomposition above gives $r=n$.
The last integer in the least common multiple divides $D_n$, so
$L=n\log D_n\ge n2^n$. As $(\log x)/x$ is eventually decreasing,
\[
                \frac{n\log L}{L}
                \le\frac{n+\log n}{2^n}\longrightarrow0.
\]
Theorem~\ref{abel} gives positive probability of the required graph
for all sufficiently large $n$. Increasing the constant covers the
finitely many remaining values. This answers \cite[Question~12.6]{schild}
and also follows from \cite[Corollary~1.4]{qli}.
\end{proof}

\subsection{Linear groups}\label{sec:linear}
\begin{proof}[Proof of Theorem~\ref{linear}]
Let $F=\F_q$ with $q=p^f$ and put $A=\GL_d(q)$. Throughout the
proof $N=|G|$ and $L=\log N$ refer to the group in the theorem,
even when we count subgroups of the larger group $A$.

\head{An elementary abelian subgroup in all four groups}
Put $a=\floor{d/2}$ and $b=d-a$. For $X$ an $a$ by $b$ matrix over
$F$, let
\[
             u(X)=\begin{pmatrix}I_a&X\\0&I_b\end{pmatrix}.
\]
These matrices have determinant one and satisfy $u(X)u(Y)=u(X+Y)$.
The only scalar among them is the identity, so the subgroup remains
isomorphic to the additive matrix space in both projective quotients.
Each entry of $X$ has $f$ independent coordinates over $\F_p$.
We therefore have a copy of $\F_p^r$ in $G$ with $r=fab$.
As $ab=\floor{d^2/4}\ge d^2/5$ for $d\ge2$, the bounds
$p^r\le |G|\le |A|\le q^{d^2}$ give
\[
 d^2\log q/5\le r\log p\le L\le\log|A|\le d^2\log q.
 \tag{11}
\]
In particular $\log|A|\le5L$ and $d\le\sqrt{5L}$. The factor $f$
in $r$ is essential here. Passing to a larger extension of a fixed
prime field increases the rank in proportion to $\log q$.

\head{Necessity}
If the lower limit is zero, pass to a subsequence on which
$\log p=o(\log L)$. By (11),
\[
                \frac{L}{5\log p}\le r\le\frac{L}{\log p}.
\]
Thus $r\to\infty$ and $\log r\sim\log L$, since eventually
$L/(5\log L)\le r\le L$. In particular
$r\log r/L\ge(\log r)/(5\log p)\to\infty$.
Lemma~\ref{uniform} again gives $M/L\to\infty$ in probability
along this subsequence.

\head{The counting problem for sufficiency}
Put $D=L+r\log L$. We will bound $s_L(G)$ by $2^{O(D)}$.
To allow for preimages under the map from $\SL_d(q)$ to $\PSL_d(q)$
we first count subgroups of $A$ of order at most $L^3$.
There are two separate issues. For one abstract group $H$ we must
bound the number of ways it can occur inside $A$. Then we must count
how many different isomorphism types $H$ can occur. We use the first
bound again in the proof of the second.

\head{Restricting a representation}
Fix $H$ of order at most $L^3$ and let $P$ be a Sylow $p$-subgroup.
Put $z=3\log L/\log p$. Starting from the trivial subgroup of $P$,
adjoin elements outside the current subgroup until we generate $P$.
Every step increases the order by a factor of at least $p$, so
$\log_p |P|\le z$ bounds the number of steps. Fix such a generating
list. A homomorphism $H\to A$ is an action of $H$ by linear maps on
$F^d$, and its restriction to $P$ is determined by at most $\floor z$
matrices in $A$. This gives at most $|A|^{\floor z}$ restrictions.
If $p>|H|$ the list is empty.

Fix a restriction and write $W$ for $F^d$ with that $P$-action.
All extensions $V$ to $H$ occur as direct summands of the same
$H$-module
\[
                  U=F[H]\otimes_{F[P]}W.
\]
Indeed, choose representatives $t$ for the left cosets $tP$.
As a vector space $U$ is a direct sum of copies $t\otimes W$, one
for each coset, with $tu\otimes w=t\otimes uw$ for $u\in P$.
The action of $H$ is by left multiplication on the first factor.
For a particular extension $V$ consider the two maps
\[
 \begin{aligned}
 \pi\colon U&\longrightarrow V,& h\otimes w&\longmapsto hw,\\
 \iota\colon V&\longrightarrow U,&
 v&\longmapsto\frac{1}{[H:P]}\sum_{tP\in H/P}t\otimes t^{-1}v .
 \end{aligned}
\]
The tensor relation makes $\pi$ well defined because $V$ restricts
to $W$. It also shows that replacing $t$ by $tu$ leaves the summand
in $\iota$ unchanged. For $g\in H$, replacing $t$ by $gt$ permutes
the cosets, and $(gt)^{-1}gv=t^{-1}v$. Thus $\iota(gv)=g\iota(v)$,
and $\pi$ is equivariant by definition. The index $[H:P]$ is prime
to $p$, hence invertible in $F$. Since $\pi$ sends each summand of
the unnormalised sum to $v$, we get $\pi\iota=1_V$ and
$U=\iota(V)\oplus\ker\pi$. This explains the use of a Sylow subgroup
when the characteristic may divide $|H|$.

\head{Counting direct summands}
Fix a decomposition $U=U_1\oplus\cdots\oplus U_m$ into nonzero
indecomposable $H$-modules, obtained by repeatedly splitting any
decomposable summand. This process terminates by finite dimension.
We have $m\le\dim_F U=d[H:P]\le dL^3$.
The part of Krull--Schmidt we need says that each indecomposable
summand $B$ of $U$ is isomorphic to some $U_j$.

To check this, let $i\colon B\to U$ and $e\colon U\to B$ be the
inclusion and projection for the splitting with summand $B$.
Writing $i_j,e_j$ for the corresponding maps for $U_j$, we have
\[
              1_B=ei=\sum_{j=1}^m (e i_j)(e_j i).
\]
At least one of these endomorphisms of $B$ is invertible. Indeed,
for an endomorphism $T$ and sufficiently large $n$, its kernels
and images have stabilised, giving
$B=\ker T^n\oplus\im T^n$. To see that the intersection is zero,
if $T^nx\in\ker T^n$ then $x\in\ker T^{2n}=\ker T^n$, and
the dimensions add up by rank-nullity. Both spaces are submodules.
Indecomposability therefore makes $T$ either invertible or nilpotent.
In the latter case $1_B-T$ is invertible by a finite geometric sum.
If two endomorphisms sum to a unit, multiply on the left by the
inverse of their sum and apply this observation. One of the two must
be a unit. Grouping terms proves the same assertion for a finite sum.

For an invertible term $(e i_j)(e_j i)$, composing $e i_j$ on the
left with the inverse of that term gives a left inverse to $e_j i$.
Hence $B$ is isomorphic to a nonzero direct summand of $U_j$, which
must be the whole of $U_j$. This proves the assertion without any
assumption of semisimplicity or extension of the field.

Decompose $V$ into indecomposables. Each is a summand of $U$ since
$V$ itself is one. There are at most $d$ of them, so a list of $d$
indices from $\{1,\ldots,m\}$, allowing repetitions and a blank
symbol, suffices to specify the isomorphism type of $V$.
For a given type, choosing a basis gives at most $|A|$ matrix
representations. We may overcount by including bases that change
the prescribed restriction. Multiplying by the number of restrictions
gives
\[
 |\Hom(H,A)|\le |A|^{\floor z+1}(1+dL^3)^d
       =2^{O(L+(L/\log p)\log L)}=2^{O(D)}.                 \tag{12}
\]
Indeed the logarithm of the list count is $O(\sqrt L\log L)=o(L)$,
while (11) gives $\log|A|\le5L$ and $L/\log p\le5r$.

\head{Counting isomorphism types}
We adapt the chain argument of \cite[Lemma 2.2]{sn}. Inside a
subgroup of $A$ of order at most $L^3$, start at the identity and
adjoin one element at a time until the subgroup is generated.
Consider a step $J<K=\langle J,y\rangle$ of index $v=[K:J]$.
The product of all the indices is at most $L^3$, so there are at
most $3\log L$ steps. We describe how to recover the abstract type
of $K$ given only that of $J$. For each known type choose once and
for all a labelled representative and a generating list of length
at most $\log|J|$, using the same doubling argument.

If $v>\sqrt L$, specify an embedding of that representative of $J$
into $A$ and the matrix $y$. These determine a concrete generated
subgroup, hence its type. By (12) and (11) this costs $O(D)$ bits.
There can be at most six such steps, since the product of their
indices is at most $L^3$.

If $v\le\sqrt L$, choose representatives $t_1,\ldots,t_v$ for the
left cosets of $J$ in $K$. For every generator $g$ in the fixed list
for $J$ and for the additional generator $y$, record for each $i$
the pair $(j,x)$ given by
\[
                       gt_i=t_jx,\qquad x\in J.
\]
Each element of $K$ is uniquely $t_iw$ for $w\in J$. In these
coordinates the record gives the permutation $(i,w)\mapsto(j,xw)$
for left multiplication by $g$. We can compute it from the known
multiplication in $J$. These permutations generate a copy of $K$,
since an element acting trivially by left multiplication fixes the
identity and hence is the identity. Thus no matrices are needed
at this step.

There are at most $(1+\log |J|)v$ entries, each with $v|J|=|K|\le L^3$
possible values. The small steps together use
$O(\sqrt L(\log L)^3)=o(L)$ bits, including their indices and the
indication of which kind of step occurs. Consequently at most
$2^{O(D)}$ types arise. For each type, every actual subgroup of that
type occurs as the image of a homomorphism into $A$. Applying (12)
once more and multiplying the two counts gives
$s_{L^3}(A)\le2^{O(D)}$.

\head{Passing to the projective groups}
The bound applies directly to subgroups of $\GL_d(q)$ and $\SL_d(q)$.
The kernel of $\SL_d(q)\to\PSL_d(q)$ consists of the scalars
$\lambda I$ with $\lambda^d=1$. The cyclic group $F^\times$ contains
$\gcd(d,q-1)$ such scalars. The full preimage of a subgroup of order
at most $L$ therefore has order at most $dL\le L^3$ for large $L$,
by (11). Distinct subgroups have distinct preimages, giving the
required count in $\PSL_d(q)$.

For $\PGL_d(q)$ the full scalar kernel has order $q-1$, which can
exceed $L^3$. Instead use the surjection
\[
 \PGL_d(q)\longrightarrow F^\times/(F^\times)^d,\qquad
 [g]\longmapsto \det(g)\,(F^\times)^d .
\]
Scaling $g$ by $\lambda$ multiplies its determinant by $\lambda^d$,
so the map is well defined. Diagonal matrices show surjectivity.
If $\det(g)=\lambda^d$, then $\lambda^{-1}g$ has determinant one,
so the kernel is precisely the image of $\SL_d(q)$, namely
$\PSL_d(q)$. For $H\le\PGL_d(q)$ of order at most $L$, the subgroup
$J=H\cap\PSL_d(q)$ has already been counted with this same cutoff.
The image of $H$ is cyclic, so choose $y\in H$ mapping to a generator,
taking $y=1$ for trivial image. Each $h\in H$ satisfies $hy^{-i}\in J$
for some $i$, whence $H=\langle J,y\rangle$. There are at most
$N=2^L$ choices for $y$. This extra factor still gives
$s_L(G)\le2^{O(D)}$.

\head{Conclusion}
A positive lower limit means that eventually $p\ge L^\delta$ for
some fixed $\delta>0$. Since $r\log p\le L$ by (11), we then have
\[
               D=L+r\log L\le (1+\delta^{-1})L.
\]
The count just proved is therefore at most $N^{O_\delta(1)}$ in
all four families. Theorem~\ref{th} applies with one fixed exponent
along the sequence and proves sufficiency.
\end{proof}

\section*{Scope and credits}
The distinction between the two probability spaces is essential.
Theorem~\ref{power} uses a correlated distribution. Theorems~\ref{th},
\ref{abel} and \ref{linear} use independent inverse-orbit bits. For
instance, the elementary abelian subgroups in Lemma~\ref{uniform}
provide many chances for independent bits to agree. Pairing some of
those bits can rule out such agreement, as in the example in
Section~\ref{sec:power}. These results leave the general case of
Alon's conjecture open.

Bangzhu Li reports that he has neither checked nor understood any
part of this work. AI systems generated the
mathematical arguments, the manuscript and the project-specific Lean
proofs. The project used OpenAI's ChatGPT (GPT-6.3 Astra Pro) and
Codex for proof search, counterexample searches, formalisation and
manuscript preparation. The computational checks are described below.

\section*{Formal verification}
The Lean~4 development proves the six statements listed below
end to end. Each name is relative to the namespace \texttt{PaperII}.
The table identifies the conclusions checked by the kernel. The
informal and formal arguments can use different intermediate results,
as illustrated below. The formal proofs use Gupta's
\texttt{EffectiveBGT} development \cite{gupta} and reuse parts of the
formalisation for symmetric groups \cite{sn}.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Theorem~\ref{power} & \texttt{Power.two\_primes} \\
Theorem~\ref{th} & \texttt{IID.independent\_bits\_real} \\
Theorem~\ref{abel} & \texttt{Families.abelian\_iff} \\
Theorem~\ref{linear} & \texttt{Families.linear\_iff} \\
Corollary~\ref{q} & \texttt{Families.question12\_6\_graph} \\
Proposition~\ref{sim} & \texttt{Power.simultaneous\_literal} \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Generation in the formal proof.}
Section~\ref{sec:encode} uses the generation theorem of Breuer and
Guralnick \cite{bg}. For the subgroup count in Theorem~\ref{power}
and Proposition~\ref{sim}, the formal proof uses a different argument
on simple sections. If $S$ is a finite simple group, $H\le S$ and
$[S:H]<2^{2^d}$ for an integer $d\ge0$, at most $2d+2$ elements
adjoined to $H$ suffice to generate $S$
(\texttt{Entropy.relative}). The proof iterates a growth estimate.
Some $x\in S$ gives $J=\langle H,x\rangle$ with
\[
     \log|H|\,\log[S:H]\le \log|S|\,\log[J:H].
\]
Here is how the estimate gives the stated number of generators. Write
$h=\log|H|$, $r=\log[S:H]$, $t=h+r$ and $u=\log[J:H]$.
After adjoining $x$ the new values are $h'=h+u$ and $r'=r-u$.
Since $hr\le tu$ and $t=h+r$, we have
\[
          h'r-2hr'=(2h+r)u-hr\ge0 .
\]
Thus, whenever $h>0$, the ratio $r/h$ decreases by a factor of at
least two at each step, until the subgroup is all of $S$.
Initially $h\ge1$ for a nontrivial subgroup, $r<2^d$, and
$t/h=1+r/h\le2^{d+1}$. After $2d+1$ steps the logarithm of the
remaining index is at most
\[
                    t\,\frac{r}{2^{2d+1}h}<1.
\]
An integer index strictly below two equals one. If $H$ is trivial
and $S$ is nontrivial, first adjoin one nonidentity element. This
can only lower the index and accounts for the extra step.

The convolution argument for an entropy maximiser was inspired by
the abstract of Khrulev \cite{khrulev}. The development proves the
entropy estimates it uses and requires no factorial bound from that work.

\paragraph{Reproduction.}
The development uses Lean~4.36.0 and Mathlib at commit
\texttt{fc4f59e577fe}. The default Lean kernel replayed the joint
export of 186 named declarations and their dependencies in an empty
environment. The axiom audit found only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The file \texttt{roots.tsv} records the types of the exported
declarations. From the extracted archive, run
\texttt{bash verify.sh --kernel} to replay the joint export.
The verification archive contains the source files, the pinned
dependency revisions, the verification scripts and both kernel
exports.

\end{document}